\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\usepackage{tikz}
\definecolor{sea}{RGB}{0,112,107}
\definecolor{rust}{RGB}{177,70,23}
\title{Hyperfine thresholds in holmium atoms}
\author{Codex 6.3 and Banica 2.2}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study the first internal excitation of a holmium atom in a magnetic field. For arbitrary spins with increasing multiplet energies we prove strict inequalities between successive sector minima. For holmium we obtain a sharp criterion for a unique change of the first excited sector, independent of all 7 spacings. In a dipole and quadrupole model the switch occurs near $0.22546$ T at $5.1007$ GHz. For bilinear coupling we classify the first excitation for all spins. For general couplings we exhibit an intervening longitudinal transition. We compute the opening of the holmium crossing by a tensor light shift and the magnetic interaction of 2 polarized atoms.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}
How much energy does it take to change the internal state of a cold holmium atom?
The answer depends on the preparation. Miao, Hostetter, Stratis and Saffman
\cite{Miao} use the uppermost hyperfine level $F=11$ for laser cooling. We
consider atoms prepared at the bottom of the spectrum in a uniform magnetic
field. Which microwave transition does one encounter first when scanning
upwards in frequency?

The only stable isotope, $^{165}{\rm Ho}$, is bosonic. Its electronic and nuclear
spins are $J=15/2$ and $I=7/2$. The 128 states in the ground electronic level
decompose as
\[
 V_{15/2}\otimes V_{7/2}=V_4\oplus V_5\oplus\cdots\oplus V_{11}.
\]
A field along $z$ mixes the summands but preserves $M=m_J+m_I$.

\begin{introthm}
On $V_{15/2}\otimes V_{7/2}$ let $D$ act on the summands $V_F$ by strictly
increasing scalars $e_F$. For $b,g>0$ and $r\geq0$ the Hamiltonian
\[
 H=D+b(gJ_z-rI_z)
\]
has a simple ground state with $M=-4$. If $r<g$, the first excitation has
$M=-3$ up to a unique positive crossing and $M=-5$ thereafter. At the
crossing it is exactly double. For $r\geq g$ it has $M=-3$ throughout.
\end{introthm}

The 7 hyperfine spacings may be prescribed arbitrarily. In fact the field
of the switch satisfies the sharp inequality
\[
 (g-r)b_*\geq \frac{3}{10}(e_5-e_4).
\]
The word sharp refers to uniformity in both the spacings and the Zeeman
coefficients. To locate the
crossing we use measured constants. With $H$ in frequency units and
$b=\mu_B B/h$, our 2-term model gives
\[
 B_*\simeq 0.22546\ {\rm T},\qquad \nu_*\simeq 5.1007\ {\rm GHz}.
\]
The 2 competing transitions have opposite circular polarizations.
Both magnetic matrix elements are nonzero.

There is an interesting historical detail. The 2 panels in Figure 3-6
of Newman \cite{Newman} cover $0$ to $0.05$ T and $1$ to $4$ T. Our
crossing lies between them. The intervening range was visited experimentally
as early as 1972, when Haberstroh, Moran and Penselin \cite{HMP} measured
4 radio-frequency transitions near $0.3$ T. Saffman and M{\o}lmer \cite{SM}
proposed using the hyperfine states as a quantum register. Yip \cite{Yip}
discusses optical trapping of a mixture of magnetic sublevels in Chapter 3
and diagonalizes the Zeeman Hamiltonian in Chapter 7, tabulating magic fields
up to $0.15$ T. We study which transition is lowest for a state-selected sample.

The ordering question makes sense for any 2 positive spins.
Write $V_J\otimes V_I=\bigoplus_{F=|J-I|}^{J+I}V_F$ and let $E_M$ denote the
lowest eigenvalue at fixed $M$.

\begin{introthm}
For positive spins $J,I$ let $D$ act on $V_F$ by strictly increasing scalars
$e_F$. For $b,g>0$, $r\geq0$ and $H=D+b(gJ_z-rI_z)$ one has
\[
 E_{M+1}-E_M
 \begin{cases}
 <-br & \text{if } M<I-J,\\
 >bg & \text{if } M\geq I-J
 \end{cases}
\]
whenever both sectors occur. In particular the ground projection is $M=I-J$.
\end{introthm}

Lieb and Mattis \cite{LM} order energies by total spin for rotation-invariant
systems. Theorem B orders them by projection in a field. In Section IV of
Rademaker, Beekman and van Wezel \cite{RBW} the ground magnetization is
identified for bilinear coupling with opposite field coefficients of equal
magnitude. Reversing the axis and fixing the sublattice spins gives this
special case of our conclusion.

For $d=J-I>0$ there remain 3 candidates for the first excitation, the minima
at $-d\pm1$ and the 2nd eigenvalue at $-d$. A comparison of slopes gives a
unique switch for $2I\leq d+3$ and $r\leq g/199$. For holmium a rational interval proof gives the full
classification in Theorem A. An analytic argument also gives this
classification when $J-I\geq16I$, with the corresponding projections. For general spins the middle
sector can intervene. We give an example where the lowest transition changes
from circular to longitudinal and then to the opposite circular polarization.

For bilinear coupling we obtain a classification for all spins. In this
exactly solvable model, related to the work of Gaudin \cite{Gaudin} and
Nepomechie and Guan \cite{NG}, we compare the 3 levels by following the
zeros of polynomial solutions on 2 real intervals.

The paper is organized as follows. Sections 1 and 2 give the matrices and
the ordering theorem. Sections 3 and 4 treat the first excitation for general
and bilinear coupling. Section 5 gives the counterexample and the sharp
holmium theorem. Sections 6, 7 and 8 discuss the microwave lines, the tensor
light shift and the magnetic interaction of 2 atoms.

\medskip
\noindent\textit{Acknowledgments.} We thank Claude for the counterexample in
Section 5, the question about the normalized difference of the 2 neighboring
energies, independent numerical checks and several useful references.

\section{Two angular momenta}

For an isolated electronic level the zero-field hyperfine interaction is a
rotation-invariant operator. The Clebsch--Gordan decomposition has multiplicity
one. Thus the most general such Hamiltonian assigns one energy to each allowed
value of the total spin. We use dimensionless angular momenta, with $F_z=J_z+I_z$
and $F_+=J_++I_+$. The letter $F$ also denotes the corresponding spin label.

\begin{defn}
For $I,J\in\{1/2,1,3/2,\ldots\}$ put $K=J+I$ and $d=J-I$. On
$V_J\otimes V_I$ consider the operators
\[
 D=\sum_{F=|d|}^K e_F P_F,\qquad
 H=D+b(gJ_z-rI_z),\qquad b>0,\quad g>0,\quad r\geq0,
\]
where $P_F$ is the orthogonal projection onto $V_F$ and $e_F<e_{F+1}$.
We write $H_M$ for the restriction to $F_z=M$ and $E_M$ for its smallest
eigenvalue.
\end{defn}

Spins and projections in a given range always advance in steps of $1$.
Two useful parameters are
\[
 t=(g+r)b,\qquad \eta=\frac r{g+r}.
\]
In the sector $M$ we then have $H_M=D_M+t(Z_M-\eta M)$, where $Z_M$ is
the restriction of $J_z$. A scalar in a matrix formula multiplies the identity.
We recall the matrix of $Z_M$ since the relative signs will matter.

\begin{prop}
In the coupled basis $|F,M\rangle$ with $\max(|d|,|M|)\leq F\leq K$, one can
choose phases so that $F_+$ has the usual positive ladder coefficients and
$Z_M$ is real tridiagonal with entries
\[
 (Z_M)_{FF}=M a_F,\quad a_F=\frac12+\frac{d(K+1)}{2F(F+1)},\qquad
 (Z_M)_{F-1,F}=-c_F\sqrt{F^2-M^2},
\]
where
\[
 c_F=\frac{\sqrt{((K+1)^2-F^2)(F^2-d^2)}}{2F\sqrt{4F^2-1}}.
\]
The off-diagonal formula is used only for adjacent allowed labels and the
diagonal entry at $F=0$ is zero.
\end{prop}

\begin{proof}
The vector operator $J$ connects only $F$ to $F,F\pm1$. Within $V_F$ its
projection is a multiple of the total angular momentum. Taking the scalar
product with the latter gives
\[
 2F(F+1)a_F=F(F+1)+J(J+1)-I(I+1).
\]
For the adjacent summands the vector coupling rule gives the factor
$\sqrt{F^2-M^2}$, with a reduced coefficient independent of $M$.
See Varshalovich, Moskalev and Khersonskii \cite{VMK} for these rules.
For clarity we can recover its magnitude by taking a trace. By rotation
invariance the trace of $J_z^2$ on the $F$ summand, with the square taken
before compression, is $(2F+1)J(J+1)/3$. Summing the squares in the rows
above gives
\[
 J(J+1)=F(F+1)a_F^2+F(2F-1)c_F^2+(F+1)(2F+3)c_{F+1}^2.
\]
Here the first term at $F=0$ and the missing edge terms are zero.
Starting with $c_{K+1}=0$, substitution gives the displayed solution by
downward recursion. A common phase on each summand fixes the negative
off-diagonal signs without changing the action of $F_+$.
\end{proof}

There is also a product basis $|m_J,m_I\rangle$ with $m_J+m_I=M$.
In particular the spectrum of $Z_M$ consists of consecutive numbers from
$\max(-J,M-I)$ to $\min(J,M+I)$. We will use the two descriptions together.

\begin{lem}
In every sector the eigenvalues of $H_M$ are simple for $t>0$. Its
normalized lowest vector $u_M$ can be taken strictly positive in the coupled
basis. With $L_M(t)=\min\operatorname{spec}(D_M+tZ_M)$, one has
\[
 E_M=L_M(t)-\eta Mt,\qquad L_M'(t)=\langle Z_Mu_M,u_M\rangle.
\]
The function $L_M$ is concave, and strictly so in dimension at least $2$.
\end{lem}

\begin{proof}
An eigenvector of an irreducible tridiagonal matrix is determined by its
first coordinate. Positivity follows by applying Perron--Frobenius to a
large scalar minus the matrix. Simplicity gives analytic dependence and
the derivative formula. With $v_j$ the remaining orthonormal eigenvectors
and $\lambda_j$ their eigenvalues for $D_M+tZ_M$, differentiation gives
\[
 L_M''(t)=-2\sum_j
 \frac{|\langle Z_Mu_M,v_j\rangle|^2}{\lambda_j-L_M}.
\]
Equality would make $u_M$ an eigenvector of both $Z_M$ and $D_M$, which
is impossible in dimension at least $2$.
\end{proof}

The field thus gives a family of small matrices, even when the full atomic
space is large. Trace identities for arbitrary spins were studied by
Karshenboim \cite{Kar}. Our use of these matrices concerns their lower edges.

\section{Ordering the magnetic sectors}

The total raising operator commutes with $D$, and the electronic raising
operator commutes with $I_z$. Using the two commutators together gives a
sign which is invisible in a comparison of diagonal entries alone.

\begin{lem}
With the phases of Section 1, all entries of the map
\[
 [D,J_+]\colon \{F_z=M\}\longrightarrow\{F_z=M+1\}
\]
are $\geq0$, and at least one is positive whenever both sectors exist.
\end{lem}

\begin{proof}
Since $J_+=[J_z,F_+]$, direct multiplication gives the entries of $J_+$
from $F$ to $F+1$ and from $F$ to $F-1$, respectively, as
\[
 c_{F+1}\sqrt{(F+M+1)(F+M+2)},\qquad
 -c_F\sqrt{(F-M)(F-M-1)}.
\]
These formulas apply when the source and target exist. The commutator
multiplies each by the difference of the final and initial energies.
Both products are positive and the entries with unchanged $F$ disappear.
The step $K\to K-1$ works for $M\leq K-2$, and $K-1\to K$ works for
$M\geq1-K$. These cover the allowed steps since $K\geq1$ and both spins
are positive.
\end{proof}

This sign gives strict inequalities even when two consecutive zero-field
multiplets are arbitrarily close.

\begin{thm}\label{order}
For the Hamiltonian of Definition 1.1 and $\delta_M=E_{M+1}-E_M$ one has
\[
 \delta_M<-br\quad(M<I-J),\qquad
 \delta_M>bg\quad(M\geq I-J).
\]
In particular the ground state is simple and has projection $I-J$.
\end{thm}

\begin{proof}
Take matrix elements from $u_M$ to $u_{M+1}$, writing $S$ and $X$ for the
elements of $F_+$ and $J_+$. The top summand alone shows that $S>0$.
Commuting $H$ first with $F_+$, then with $J_+$, gives
\[
 (\delta_M+br)S=b(g+r)X,\qquad
 (\delta_M-bg)X=\langle [D,J_+]u_M,u_{M+1}\rangle>0.
\]
Consequently $(\delta_M+br)(\delta_M-bg)>0$ throughout the positive
half-line. Continuity fixes the alternative as soon as we know it at one end.

At $b=0$ the lowest energy in sector $M$ is $e_{\max(|d|,|M|)}$. Outside
the central multiplet this fixes the sign at once. For two projections in
the central multiplet, $d\ne0$, the slope of their difference at zero is
\[
 (g+r)a_{|d|}-r,\qquad
 a_{|d|}=\begin{cases}
 (J+1)/(d+1)&d>0,\\
 -J/(1-d)&d<0.
 \end{cases}
\]
This slope is larger than $g$ in the first case and smaller than $-r$ in
the second. If $d=0$ there is no central step. This proves the claim.
\end{proof}

For the microwave problem we also need the matrix element of the magnetic
moment. In the following formula we suppress the common factor $-\mu_B$.

\begin{cor}\label{lines}
Let $G_+=gJ_+-rI_+$. Every pair of adjacent sector minima is connected by
a magnetic dipole transition. More precisely,
\[
 \langle G_+u_M,u_{M+1}\rangle
 =\frac{E_{M+1}-E_M}{b}\langle F_+u_M,u_{M+1}\rangle
\]
is different from zero for all $b>0$.
\end{cor}

\begin{proof}
Take the matrix element of $[H,F_+]=bG_+$ and apply Theorem \ref{order}.
\end{proof}

There is also a way to follow the redistribution among the zero-field
multiplets. For the probability of finding $F$ at a fixed $M$, put
$p_F(t)=u_M(F)^2$, using the positive real components.

\begin{prop}\label{weights}
For $0<t_1<t_2$ in any sector of dimension at least $2$, the ratios
$p_F(t_2)/p_F(t_1)$ are strictly increasing in $F$. In particular the
expectation of every strictly increasing function of $F$ increases with $t$.
\end{prop}

\begin{proof}
Divide the two eigenvalue equations by $t_i$. The resulting matrices
$Z_M+s_iD_M$ have $s_1>s_2$ and the same off-diagonal entries $-q_F$
between $F$ and $F+1$. Write $u,v$ for their positive ground vectors,
$\lambda,\lambda'$ for their lowest eigenvalues and set
\[
 W_F=q_F(u_Fv_{F+1}-v_Fu_{F+1}).
\]
The two boundary values, before the first index and at the last, are zero.
Subtraction gives
\[
 W_F-W_{F-1}=u_Fv_F\big((s_2-s_1)e_F-\lambda'+\lambda\big).
\]
The bracket decreases strictly and its weighted sum is zero. Every proper
partial sum is therefore positive. This proves that $v_F/u_F$ increases.
The last assertion follows by taking the covariance of two increasing
functions under $p_F(t_1)$, one of them the likelihood ratio.
\end{proof}

\section{The first excitation}

We first allow arbitrary strictly increasing energies. There are two separate
issues. A level can rise inside the ground sector, and the lowest levels in the
two neighboring sectors can exchange their order. Write
\[
 d=J-I>0,\quad n=2I,\quad K=n+d,\qquad
 C=-d,\quad L=-d-1,\quad R=-d+1.
\]
We use the letters $C,L,R$ only as values of the projection. The central and
right blocks have size $n+1$ and the left block has size $n$. Theorem
\ref{order} reduces the search to $E_L,E_R$ and the second eigenvalue of $H_C$.

\begin{lem}\label{compression}
Suppose $n\leq d+3$ and $\eta\leq1/6$. Then the second eigenvalue of $H_C$
is strictly larger than $E_L$ for every $t>0$.
\end{lem}

\begin{proof}
Delete the $F=d$ row and column of $H_C$. Subtract $H_L$ from the
compression and divide by $t$. The unknown energies cancel. We obtain a
tridiagonal matrix with diagonal
\[
 A_F-\eta,\qquad A_F=\frac12+\frac{d(K+1)}{2F(F+1)}.
\]
For $f\geq d+2$ the magnitude of the off-diagonal between $f-1$ and $f$ is
\[
 q_f=\frac{(2d+1)\sqrt{(K+1)^2-f^2}}
 {2f\sqrt{4f^2-1}\big(1+\sqrt{(f^2-(d+1)^2)/(f^2-d^2)}\big)}
 <\frac{(2d+1)(K+1)}{6f^2}.
\]
Indeed the last square root in the denominator is at least $1/\sqrt2$ and
$f\geq5/2$. Missing edges are assigned weight zero.

In the first row $A_{d+1}-q_{d+2}>1/2$ by
$3d(d+2)>(2d+1)(d+1)$. For the other rows put $u=F(F+1)$. Then
\[
 A_F-q_F-q_{F+1}
 \geq\frac12-\frac{K+1}{6u}
       \left(d+2+\frac{2d+1}{u}\right)>\frac16.
\]
Here $K+1\leq2(d+2)$ and $u\geq(d+2)(d+3)>2d+1$.
Strict diagonal dominance gives positive definiteness. The minimum of the
compression therefore exceeds $E_L$, and interlacing gives the result.
\end{proof}

We next compare the derivatives. The crude estimates are
\[
 L_R'(t)\geq-J+1,\qquad
 L_L'(t)\leq L_L'(0)=-J+\alpha,\qquad
 \alpha=\frac{n-1}{d+2}.
\]
The first follows from the least possible $m_J$, and the second from
concavity and the diagonal entry at $F=d+1$. When $n=d+3$ we have
$\alpha=1$, so these estimates leave no room for the nuclear Zeeman term.
The following observation supplies a uniform margin.

\begin{lem}\label{tails}
Let $\phi$ be a normalized lowest eigenvector of $Z_R$. If $n\leq d+3$
and $\alpha\geq9/10$, then its squared mass on $F\geq d+2$ is
\[
 q=\frac{n(n-1)(6d+n+4)}{(2d+n)(2d+n+1)(2d+n+2)}>\frac15.
\]
This assertion concerns the field operator alone.
\end{lem}

\begin{proof}
At $C$, the lowest product vector of $J_z$ is $|-J,I\rangle$.
Its squared coefficient on the $F$ summand is
\[
 w_F=\frac{(2F+1)(2J)!(2I)!}{(K-F)!(K+F+1)!}.
\]
This is the extremal Clebsch--Gordan coefficient squared. Alternatively,
the successive ratios follow by inserting the square roots into the
tridiagonal equation $Z_Cu=-Ju$. Normalization follows by telescoping
the difference of $1/((K-F)!(K+F)!)$ and
$1/((K-F-1)!(K+F+1)!)$, with the last missing term zero.

Acting by $F_+$ on this product vector gives $\sqrt{2J}\phi$ up to phase.
The squared coefficients at $R$ are therefore
\[
 \frac{(F+d)(F-d+1)}{2J}w_F.
\]
Subtracting the first two from $1$ yields $q$. In its numerator use
$n\geq(9d+28)/10$ and in its denominator use $n\leq d+3$.
The resulting lower bound exceeds $1/5$, since
\[
 5(9d+28)(9d+18)(69d+68)>1000(3d+3)(3d+4)(3d+5),
\]
as one sees by expanding.
\end{proof}

The next proof uses two estimates on opposite sides of a single scale.
Only the spacing between the second and third multiplets sets this scale.

\begin{prop}\label{slopes}
If $d>0$ and $n\leq d+3$, then for arbitrary strictly increasing multiplet
energies one has
\[
 L_R'(t)-L_L'(t)>\frac1{100}
\]
at every $t>0$.
\end{prop}

\begin{proof}
The crude bounds suffice if $\alpha<9/10$. Otherwise $n\geq2$ and we put
$Q=e_{d+2}-e_{d+1}>0$.

Suppose first that $Q/t\leq40$. Concavity bounds $L_L'(t)$ from above
by the chord from $0$ to $t$. Use just $F=d+1,d+2$ as a trial space for
the endpoint. After removal of $e_{d+1}$, division by $t$ and subtraction
of $-J+\alpha$, the trial matrix is
\[
 \begin{pmatrix}0&-v\\-v&w\end{pmatrix},\qquad
 w=\frac Qt+\frac{d(K+1)}{(d+2)(d+3)},\quad
 v^2=\frac{\alpha(d+1)(K+3+d)}{(d+2)(2d+5)}.
\]
Here $w\leq42$ and $v^2\geq\alpha/2\geq0.45$. The second estimate follows
by expanding and using $n\geq2$ and $d\geq1/2$. Adding $1/100$ to both
diagonal entries leaves the determinant negative. This improves the
upper bound on $L_L'$ by more than $1/100$.

Suppose now that $Q/t>40$. Let $p$ be the squared mass of $u_R$ on
$F\geq d+2$. Comparing the lower bound on $D_R$ with the trial vector
$F=d$ gives
\[
 e_d+Qp+t(-J+1)\leq L_R(t)\leq e_d+t(1-d)a_d,
 \qquad p\leq\frac{nt}{(d+1)Q}<\frac7{120}.
\]
Choose the phase of $\phi$ so that $\langle u_R,\phi\rangle\geq0$.
By Lemma \ref{tails} we have
\[
 \|u_R-\phi\|\geq\sqrt q-\sqrt p>
 \sqrt{1/5}-\sqrt{7/120}>1/5.
\]
The gap above the lowest eigenvalue of $Z_R$ is $1$. Thus
\[
 L_R'(t)+J-1\geq1-|\langle u_R,\phi\rangle|^2
 \geq\frac12\|u_R-\phi\|^2>\frac1{50}.
\]
This time we have improved the lower bound on $L_R'$. In both cases use
$\alpha\leq1$ to conclude.
\end{proof}

We can now decide which of the three candidates gives the threshold.

\begin{thm}\label{switch}
For $J>I>0$, $2I\leq J-I+3$ and $0\leq\eta\leq1/200$, let the $e_F$
be strictly increasing. There is a unique $t_*>0$ such that the first
excited sector is $R$ below $t_*$ and $L$ above $t_*$. At $t_*$ the
first excited level is exactly double and the two slopes differ by more
than $1/100-2\eta$ in the variable $t$.
\end{thm}

\begin{proof}
Lemma \ref{compression} excludes the central competitor. The difference
$E_R-E_L=L_R-L_L-2\eta t$ starts at $e_d-e_{d+1}<0$ and is strictly
increasing by Proposition \ref{slopes}. Dividing by $t$ and taking
$t\to\infty$ gives $1-2\eta>0$ by the product basis. Simplicity within
each sector and strict ordering on both sides finish the proof.
\end{proof}

In particular the crossing persists under any variation of the hyperfine
spacings preserving the order. The proof also gives quantitative control.
If each $e_F$ changes by at most $\varepsilon$ and $\eta<1/200$ is fixed,
each sector minimum changes by at most $\varepsilon$ by the variational
principle. Hence the crossing moves by at most
$2\varepsilon/(1/100-2\eta)$ in $t$. The estimate is uniform and quite
conservative for holmium.

It is natural to ask how far this argument extends. A specific obstruction
appears if we omit the spin restriction.

\begin{prop}
For some strictly increasing spectra and $J>I$ the function $L_R-L_L$
fails to be increasing.
\end{prop}

\begin{proof}
Take $J=11$, $I=10$, $e_1=0$, $e_2=\varepsilon$ and $e_F=N+F$ for
$F\geq3$. At fixed $t>0$ the lower edges tend, as $N\to\infty$ and
$\varepsilon\to0$, to those of the compressions to $F\leq2$ with both
energies zero. Indeed a minimizing unit vector has squared mass $O(1/N)$
outside that space. At $M=0$ the limiting matrix has zero diagonal and
off-diagonal $-2\sqrt6\,t$. At $M=-2$ it is the scalar $-14t/3$. Thus
\[
 L_R(t)-L_L(t)\longrightarrow (14/3-2\sqrt6)t.
\]
Comparison at $t=1,2$ gives the assertion for finite $N$ and sufficiently
small positive $\varepsilon$.
\end{proof}

The comparison of the slopes alone therefore has its limits. Section 5
will exhibit an actual change in the list of sectors. For given algebraic
data the number of changes can be determined by a finite test. In the spirit
of the discriminant method of Bhattacharya and Raman \cite{BR}, let
$P_M(x,t)=\det(x-H_M)$. It is enough to isolate the positive roots of the
three pairwise resultants in $x$ for $C,L,R$. Indeed, if $\eta\leq1/2$
and $d>0$, none of these resultants vanishes identically. At $t=0$ a
shared eigenvalue must have the same $F$ in both blocks, and its two
derivatives $M(a_F-\eta)$ are distinct. At positive $t$ the roots within
each block are simple. Sturm counts at the candidate fields and at one
interior point in each complementary interval decide which of the three
levels is lowest, including possible ties. This test does not require
following any of the higher sectors.

\section{Bilinear coupling}

The magnetic dipole term alone gives the isotropic exchange Hamiltonian
$D=A\,\mathbf I\cdot\mathbf J$ with $A>0$. The spacings are now fixed up
to scale. After removal of the scalar $-\eta Mt$, this is a 2-site rational
Gaudin magnet in a field, in the family originating with Gaudin \cite{Gaudin}.
Equivalently the nuclear spin can be realized on the symmetric subspace of
$2I$ spins $1/2$. This gives the homogeneous central spin model with central
spin $J$. Nepomechie and Guan \cite{NG} obtained its exact spectrum, including
a Bethe ansatz and a differential equation for a polynomial of roots. For
the atomic Breit--Rabi Hamiltonians of hydrogen and sodium see also Oh,
Huang, Peskin and Kais \cite{Oh}.

We are interested in the order of the 3 candidates for the lowest excitation.
For this purpose we use a real form of the confluent Heun equation with
positive charges in the equations for the roots. We track the zeros on
both sides of a singular point, and compare the resulting eigenvalues.

We give the argument in units of $A$, so that in this section $A=1$ and
$t=b(g+r)/A$. We allow $g,r\geq0$ with $g+r>0$. The ordering proof still
applies at $g=0$ since it uses $g+r>0$ and the strict inequalities at zero.

\begin{thm}\label{linear}
Assume $D=A\,\mathbf I\cdot\mathbf J$, $A>0$ and $J>I>0$.
If $g>r$, the first excitation changes once from $R$ to $L$. If $g\leq r$,
it stays at $R$ for all positive fields. For $J<I$ interchange the spins
and coefficients and reverse the projection. For $J=I$, the first excitation
is at $M=-1$ if $g>r$ and at $M=1$ if $g<r$, with both present if $g=r$.
\end{thm}

\begin{proof}
We divide the proof into four steps. The first converts the three matrices
into differential operators with a common potential. The second gives the
zeros of the eigenfunctions. The third compares the neighbors and the
last excludes the second central level.

\medskip
\noindent\textit{The three differential operators.}
Start with $d=J-I>0$ and $n=2I$. Subtract the same scalar
$-IJ-Jt+\eta dt$ from each Hamiltonian and multiply by $2$. Put
\[
 p=x(1-x),\qquad V=-n-t+2(K+1)tx+t^2p,\qquad \gamma=1-2\eta.
\]
With $\partial=d/dx$ introduce the Jacobi expression
\[
 {\cal J}_{a,c}=-p\partial^2-[a+1-(a+c+2)x]\partial.
\]
The three transformed operators are
\[
 \begin{aligned}
 {\cal L}_C&={\cal J}_{0,2d}+V,\\
 {\cal L}_L&={\cal J}_{1,2d+1}+V+2d+2-\gamma t,\\
 {\cal L}_R&={\cal J}_{1,2d-1}+V+\gamma t.
 \end{aligned}
\]
To see this directly, index the product basis by $j=m_J+J$ and
$i=I-m_I$. In each row of the following table the index $k$ goes from
$0$ to $m$.
\[
 \begin{array}{c|cc|ccc}
 &j&i&m&l&a\\ \hline
 C&k&k&n&2J&0\\
 L&k&k+1&n-1&2J&1\\
 R&k+1&k&n&2J-1&1
 \end{array}
\]
Send the $k$th normalized product vector to
\[
 (-1)^k e^{-tx}x^k(1-x)^{m-k}
 \sqrt{\binom mk\binom lk/(k+1)^a}.
\]
The functions form a basis of exponentials times polynomials of degree at
most $m$. Applying the displayed differential expressions to these functions
gives the diagonal and upper neighbor coefficients
\[
 nj+2Ji-2ij+2t(j-\eta(j-i)),\qquad
 \sqrt{(j+1)(i+1)(2J-j)(n-i)}.
\]
The lower coefficient is the same neighbor formula with $i,j$ reduced by
$1$. These are exactly the entries of the shifted and doubled Hamiltonian,
by $2\mathbf I\cdot\mathbf J=2I_zJ_z+I_+J_-+I_-J_+$.

\medskip
\noindent\textit{Location and motion of the zeros.}
We need the roots on both sides of $1$.
The electrostatic description is related to the extended Heine--Stieltjes
polynomials studied by Pan, Bao, Zhai, Cui and Draayer \cite{Pan}.
For each of our three operators seek $e^{-tx}P(x)$, with $P$ monic of degree
$m$. Its simple roots away from $0,1$ must obey
\[
 \sum_{k\ne j}\frac{2}{y_j-y_k}+\frac{a+1}{y_j}
       +\frac{c+1}{y_j-1}=2t.
\]
For each $s=0,\ldots,m$ take $s$ ordered roots in $(0,1)$ and the rest
ordered in $(1,\infty)$. Minimize
\[
 \sum_j\big(2ty_j-(a+1)\log y_j-(c+1)\log|y_j-1|\big)
       -2\sum_{j<k}\log(y_k-y_j).
\]
The function tends to infinity at the boundary and at infinity. Its Hessian
is a positive diagonal matrix plus a graph Laplacian with positive edge
weights. Thus each chamber has exactly one solution. On conjugating the
operator by $e^{-tx}$ its action on $P$ has degree at most $m$, and the
root equations force it to vanish at the $m$ roots. It is therefore a scalar
multiple of $P$. The constant polynomial when $m=0$ is included.

On $(0,1)$ the weight is $x^a(1-x)^c$ and the leading coefficient in
divergence form is $p$ times that weight. On $(1,\infty)$ use the negative
operator with weight $x^a(x-1)^c$ and leading coefficient $-p$ times
the weight. In both intervals these leading coefficients are positive.
The weighted Wronskian of any two of our solutions vanishes at the
endpoints, by regularity at $0,1$ and exponential decay at infinity.

On any nodal interval of a solution at the smaller eigenvalue, a solution
at the larger eigenvalue must have a zero inside.
Otherwise choose both positive there. Write $u$ for the lower solution,
$v$ for the higher one and $P_0$ for the positive leading coefficient
in divergence form. Then $P_0(u'v-uv')$ has strictly positive derivative,
while its left value is at least zero and its right value at most zero.
This is impossible. Thus on $(0,1)$ the eigenvalues increase with $s$.
On the exterior interval their order reverses. In particular the ground
polynomial has all its roots above $1$, and for $m\geq1$ the first excited polynomial
has one root in $(0,1)$ and one between each consecutive pair of exterior
ground roots.

Differentiate the equilibrium equations with respect to $t$. If $T$ is the
Hessian, the vector of velocities satisfies $Ty'=-2{\bf 1}$. At a largest
component the Laplacian term is at least zero, so even this component is
strictly negative. Consequently each positive ground function $v$ satisfies
\[
 \partial_t\partial_x\log v=-1+
 \sum_j\frac{y_j'}{(y_j-x)^2}<0\qquad (0<x<1).
\]

\medskip
\noindent\textit{Comparison of the two neighbors.}
Write $v_L,v_R$ for their positive ground functions. A direct conjugation gives
\[
 (1-x)^{-1}{\cal L}_R(1-x)
      ={\cal L}_L+2\gamma t-\frac{2d}{1-x}.
\]
Pair the equation for $v_R/(1-x)$ with $v_L$ in the left weight.
The boundary term at $1$ is $O((1-x)^{2d})$ and vanishes. Undoing the
doubling gives
\[
 E_R-E_L=\gamma t-d\,E_t\big((1-x)^{-1}\big),
\]
where the probability density for $E_t$ is proportional to
$x(1-x)^{2d}v_Lv_R$ on $(0,1)$. Differentiation of this expectation gives
the covariance of the increasing function $(1-x)^{-1}$ and the strictly
decreasing function $\partial_t\log(v_Lv_R)$. The covariance is strictly
negative. All integrals converge since $2d\geq1$.

If $\gamma>0$ the difference thus has derivative larger than $\gamma$.
It starts at $-(d+1)$ and has exactly one zero. Since $(1-x)^{-1}>1$
in the open interval, we also obtain the explicit bounds
\[
 \frac{d}{\gamma}<t_*<\frac{d+1}{\gamma}.
\]
For $\gamma\leq0$ the difference
is strictly negative everywhere by the same identity.

\medskip
\noindent\textit{Exclusion of a central excitation.}
Let $u_0,u_1$ be the first two central functions. Write
\[
 q=-u_0'/u_0=t+\sum_j A_j,\qquad A_j=(y_j-x)^{-1},\qquad
 w=(\partial+q)u_1.
\]
The roots $y_j$ are those of the central ground polynomial. By the
interlacing just proved, the residues of $u_1/u_0$ all have the same sign.
Indeed the numerator and the derivative of the denominator alternate
signs together at the poles. The polynomial part of the ratio is constant.
Since $w=u_0(u_1/u_0)'$, after a choice of sign $w$ is $e^{-tx}$ times a
positive linear combination of
\[
 \frac{\prod_{k\ne j}(y_k-x)}{y_j-x}.
\]
In particular $w>0$ on $(0,1)$ and $w'/w\leq2\max_j A_j-q$.

If $\Lambda$ is the second eigenvalue of $\mathcal L_C$, differentiation of
the equation for $u_1$ and use of the equation for $u_0$ give
\[
 [\,{\cal J}_{1,2d+1}+V+2d+2+p'q+2pq'\,]w=\Lambda w.
\]
Indeed factoring $\mathcal L_C$ minus its lowest eigenvalue with right
factor $\partial+q$ and reversing the two factors gives this identity.

For $\gamma\geq0$ compare with $\mathcal L_L$ and set $h_0=(1-x)^{2d}wv_L$.
For $\gamma<0$ compare with the conjugated right operator and set
$h_0=(1-x)^{2d-1}wv_R$. Subtracting the ground equations by integration
against the left weight gives the difference of the doubled eigenvalues
times $\int_0^1ph_0$. The right side is
\[
 \int_0^1ph_0(p'q+2pq'+U)\,dx,\qquad
 U=\begin{cases}
 \gamma t&\gamma\geq0,\\
 -\gamma t+2d/(1-x)&\gamma<0.
 \end{cases}
\]
Both ground functions decrease in $x$ by their root representations. Hence
$h_0'/h_0\leq2A_*-q$ with $A_*=\max_j A_j$. Integrating by parts gives
\[
 \int_0^1 ph_0(p'q+2pq')\,dx
 =\frac12\int_0^1p^2h_0\big(3q'-(h_0'/h_0)q\big)\,dx>0,
\]
because $3q'-(h_0'/h_0)q\geq3A_*^2-(2A_*-q)q\geq2A_*^2$.
This excludes the second central level.

Finally interchange $J,I$ and reverse the axis for $J<I$. When $J=I$ the
blocks at $1,-1$ have identical off-diagonals and diagonal difference
$\gamma t$ by Section 1. For $\gamma\geq0$ the central and left proof
still applies with $d=0$, including the exponent $2d=0$ in $h_0$. Symmetry
gives the remaining case. This proves the theorem.
\end{proof}

There is a physical interpretation of the interval for the crossing.
Consider the quadratic approximation of Holstein and Primakoff \cite{HP}
around the state $m_J=-J,m_I=I$. Introduce 2 independent bosonic modes
$a,c$, replacing $J_z,I_z$ by $-J+a^*a,I-c^*c$ and $J_+,I_+$ by
$\sqrt{2J}\,a^*,\sqrt{2I}\,c$. Keeping terms of degree 2 gives, up to a scalar,
\[
 {\cal H}_2=\alpha a^*a+\beta_0 c^*c+\sqrt{IJ}\,(ac+a^*c^*),
 \quad \alpha=I+(1-\eta)t,\quad \beta_0=J+\eta t.
\]
The commutator with $\mathcal H_2$ on the span of $a^*,c$ has matrix
\[
 \begin{pmatrix}\alpha&-\sqrt{IJ}\\ \sqrt{IJ}&-\beta_0\end{pmatrix}.
\]
As $\alpha\beta_0>IJ$, it has one eigenvalue of each sign. Using also the
adjoint pair gives the 2 positive frequencies
\[
 \omega_\pm=\frac{\sqrt{(\alpha+\beta_0)^2-4IJ}
                    \ \pm(\alpha-\beta_0)}{2}.
\]
These modes have opposite circular polarizations, as in the 2-sublattice
resonance problem of Kaplan and Kittel \cite{KK}. Their difference is
$\gamma t-d$. Thus for $g>r$ the quadratic model predicts $\gamma t_*=d$.
The exact result puts the correction strictly between 0 and 1, for every
pair of spins $J>I$. No accuracy assumption on the oscillator approximation
enters the proof.

\section{The central excitation and the holmium criterion}

For a general increasing sequence of energies one has to distinguish 2
questions. Do the minima of the neighboring sectors exchange order just
once? Does the lower of these 2 levels always give the first excitation?
We first show that the answer to the latter question is negative, even
when $r=0$. We return here to the units of Section 1, with $t=(g+r)b$.

Write $E_C^{(2)}$ for the 2nd eigenvalue of $H_C$. The 3 candidates
$E_R,E_C^{(2)},E_L$ correspond to changes in projection of $1,0,-1$.
All 3 transitions can be seen by a magnetic probe, with the appropriate
polarization. For the outer transitions this follows from Corollary
\ref{lines}. For the central one we have the following fact.

\begin{prop}\label{longitudinal}
In any sector $M$ of dimension at least $2$, let $u,v$ be normalized
eigenvectors of $H_M$ for its lowest $2$ eigenvalues in increasing order.
The longitudinal matrix element satisfies
\[
 b\langle (gJ_z-rI_z)u,v\rangle=-\langle Du,v\rangle\ne0
\]
for every positive field.
\end{prop}

\begin{proof}
Choose $u>0$ and $v$ real. In the coupled basis $v$ has exactly one
change of sign, ignoring zeros. Indeed it has at least one by orthogonality.
If there were at least 3 sign intervals, the restrictions of $v$ to these
intervals, extended by zero, would span a space of dimension at least 3
with Rayleigh quotient at most the 2nd eigenvalue. To see the bound,
multiply each $v_i$ by a factor $a_i$ constant on each interval. Subtracting
the 2nd eigenvalue times the squared norm from the quadratic form gives
a sum over neighboring indices $i,j$ of
$-(H_M)_{ij}v_iv_j(a_i-a_j)^2$, which is at most zero.
This contradicts simplicity and the variational principle.
Choose the sign so the positive entries of $v$ come last. Subtract from
$D$ a scalar between the energies of the last negative and first positive
indices. Each nonzero term of the resulting scalar product is positive.
The equality follows from $\langle H_Mu,v\rangle=0$.
\end{proof}

Here is Claude's counterexample. Only the first 12 rows of each matrix
will require calculation.

\begin{thm}\label{central}
Take $J=161/2$, $I=80$, $r=0$ and $e_{1/2}=0$. Put
\[
 e_{3/2+k}=69+k/1000\quad(0\leq k\leq10),\qquad
 e_{25/2+k}=10^6+1000k\quad(0\leq k\leq148).
\]
At $t=9/10,1,3/2$ the first excitation belongs respectively to $R,C,L$,
in each case strictly. Thus at least $2$ changes occur, with an open
interval of longitudinal transitions between circular ones.
\end{thm}

\begin{proof}
Count the eigenvalues below a test value $x$ by elimination of $H_M-x$
starting at the smallest allowed $F$. With the notation of Section 1 the
successive pivots are
\[
 p_F=e_F+tMa_F-x-\frac{t^2 c_F^2(F^2-M^2)}{p_{F-1}},
\]
omitting the last term in the first row. The following table gives all
indices $F$ of negative pivots. A dash means the set is empty.
\[
 \begin{array}{cc|ccc}
 \toprule
 t&x&R&C&L\\
 \midrule
 9/10&-2&23/2&1/2&\text{--}\\
 1&-9&\text{--}&1/2,\,23/2&\text{--}\\
 3/2&-239/5&\text{--}&3/2&23/2\\
 \bottomrule
 \end{array}
\]
For verification, up to $F=23/2$ the recurrence uses only rational
operations and gives $|p_F|>5$ in every row. At $F=25/2$ and beyond
all pivots exceed $990000$ by induction, using $tJ<121$ as a bound
on every matrix entry of $tZ_M$. The short calculation is included in
\texttt{central.py}. By inertia the counts below $x$ are the numbers of
entries in the corresponding cells. Theorem \ref{order} excludes all more
distant sectors. Continuity gives the conclusion on open intervals.
\end{proof}

At $t=1$ the 3 energies $E_R,E_C^{(2)},E_L$ are approximately
$-8.768,-9.106,-8.909$. Figure 1 follows them across the interval of
interest. The proof uses only the 3 rational fields and makes no assumption
on the number of zeros between them.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=23cm,y=2cm,font=\small]
\foreach \y in {-1,-.5,0,.5,1}{
 \draw[black!14] (.9,\y)--(1.45,\y);
 \node[left] at (.9,\y) {$\pgfmathprintnumber{\y}$};}
\draw[black!55] (.9,1.22)--(.9,-1)--(1.45,-1);
\foreach \x in {.9,1,1.1,1.2,1.3,1.4}{\draw (\x,-1)--++(0,-.04);
 \node[below] at (\x,-1.04) {\pgfmathprintnumber{\x}};}
\node at (1.45,-1.18) {$t$};
\draw[black!45,densely dotted] (.9529,-1)--(.9529,1.1);
\draw[black!45,densely dotted] (1.3335,-1)--(1.3335,1.1);
\draw[black!70,thick,dashed] (.9,0)--(1.45,0);
\draw[sea,very thick] plot[smooth] coordinates {(.9,-.933)(.925,-.533)(.95,-.240)(.975,-.023)(1,.141)(1.025,.270)(1.05,.375)(1.075,.463)(1.1,.538)(1.15,.662)(1.2,.765)(1.25,.853)(1.3,.933)(1.35,1.006)(1.4,1.075)(1.45,1.14)};
\draw[rust,very thick] plot[smooth] coordinates {(.9,-.224)(.95,-.212)(1,-.197)(1.05,-.178)(1.1,-.155)(1.15,-.129)(1.2,-.099)(1.25,-.065)(1.3,-.028)(1.35,.014)(1.4,.060)(1.45,.111)};
\fill (.9529,-.211) circle[radius=2pt];
\fill (1.3335,0) circle[radius=2pt];
\node[sea] at (1.073,.85) {$E_R-E_L$};
\node[rust] at (1.13,-.42) {$E_C^{(2)}-E_L$};
\node at (1.24,.15) {$0$};
\node at (.927,.48) {$R$};\node at (1.143,-.79) {$C$};\node at (1.39,-.79) {$L$};
\end{tikzpicture}
\caption{The 3 candidates in Theorem \ref{central}, relative to $E_L$.
The letters mark the sector of the lowest excitation. The dotted lines
are numerical locations of the changes, near $0.953$ and $1.334$.}
\end{figure}

The counterexample leaves the comparison of the 2 outer levels open.
The following formulation due to Claude separates it from the central
excitation. In particular it avoids the difficulty in Proposition 3.5,
which concerns the unscaled difference.

\begin{question}\label{newquestion}
For arbitrary spins $J>I>0$ and strictly increasing multiplet energies,
does the function
\[
 \Phi(t)=\frac{L_R(t)-L_L(t)}{t}
\]
have strictly positive derivative for all $t>0$?
\end{question}

Indeed $\Phi$ starts at $-\infty$ and tends to $1$, and the 2 minima
coincide when $\Phi=2\eta$. The identity
\[
 t^2 \Phi'(t)=\langle Du_L,u_L\rangle-\langle Du_R,u_R\rangle
\]
follows by differentiation. In the bilinear case the expectation formula
of Section 4 answers the question affirmatively, since the expectation of $(1-x)^{-1}$ is positive and decreases strictly with $t$.

One can test this question by merging the first 2 multiplets. The loss
in this operation gives a sharp constant.

\begin{lem}\label{merger}
Fix $J>I>0$ and write $h_d=e_{d+1}-e_d$ and
$p=2d(2d+1)/(2J(2J+1))$. The following assertions are equivalent.

\smallskip
\noindent (1) For all strictly increasing spectra, $\Phi'(t)>0$ at every $t>0$.

\noindent (2) If $e_d=e_{d+1}$ and all later spacings are positive, then
$\langle Du_L,u_L\rangle\geq\langle Du_R,u_R\rangle$ at $t=1$.

\noindent (3) For all strictly increasing spectra, $t^2\Phi'(t)\geq p h_d$
at every $t>0$.

\smallskip
\noindent When these hold, $p$ is optimal both in (3) and in
$(g-r)b_*\geq p h_d$ at the crossing of the neighboring minima,
uniformly over $g>r\geq0$ and all strictly increasing spectra.
\end{lem}

\begin{proof}
The first assertion implies the 2nd by continuity, using simplicity at
positive field. Assume the 2nd. Subtract $e_{d+1}$ and divide by $t$.
For the new potential $v_i=(e_i-e_{d+1})/t$ the field coefficient is 1.
Raise $v_d$ to zero. This does not affect the left block. On the right
the Wronskian argument in Proposition \ref{weights} applies to a diagonal
change positive at the first index and zero elsewhere. Indeed the bracket
in that argument is now the change of potential minus the change of
eigenvalue, so again its proper weighted partial sums are positive.
The ratio of the new ground vector to the old one increases with $F$.

Thus the expectation of the new potential can only increase when we
replace the old vector by the new one. On the old vector the change of
potential already adds $h_d u_R(d)^2/t$. By Proposition \ref{weights}
the probability $u_R(d)^2$ is at least its limit at infinite field.
By the extremal coefficients in the proof of Lemma \ref{tails} this limit
is exactly $p$. Applying the 2nd assertion after the merger and multiplying
by $t$ gives the 3rd assertion. It implies the first since $p h_d>0$.

For optimality let $e_d=0$ and $e_F=1+\varepsilon(F-d-1)$ for $F>d$.
Taking $t\to\infty$ and then $\varepsilon\to0^+$, the difference of the
2 expectations of $D$ tends to the free right mass at $d$, namely $p$.

Finally for $g>r$ the equation $\Phi(t_*)=2\eta$ has a unique solution.
As $t_*=(g+r)b_*$, integration gives
\[
 (g-r)b_*=t_*(1-\Phi(t_*))
          =t_*\int_{t_*}^\infty \Phi'(v)\,dv\geq p h_d.
\]
For fixed energies $t_*\to\infty$ as $\eta\uparrow1/2$. The middle
expression tends to $\lim_{v\to\infty}v^2\Phi'(v)$, which exists by
convergence of the 2 ground vectors to those of the field operators.
Use the same family of energies and then let $\varepsilon\to0^+$.
\end{proof}

For holmium the merger leaves 6 freely variable energies. We use a finite
rational calculation to compare the 2 expectations over their full range.

\begin{thm}\label{horatio}
Take $J=15/2$, $I=7/2$ and arbitrary strictly increasing $e_F$.
With $h_4=e_5-e_4$ we have
\[
 t^2\Phi'(t)\geq\frac{3}{10} h_4
\]
for every $t>0$. For $g>r$ the first excitation changes exactly once
from $R$ to $L$, at a transverse crossing with $(g-r)b_*\geq 3h_4/10$.
Both constants are optimal. For $g\leq r$ it remains at $R$.
\end{thm}

\begin{proof}
By Lemma \ref{merger} it suffices for the derivative bound to consider
$t=1$, $e_4=e_5=0$. Write $v_i=e_i$ in this reduced problem.

\medskip
\noindent\textit{Elimination.} For $6\leq i\leq11$ set $x_i=v_i/(1+v_i)$, so
$0\leq x_6\leq\cdots\leq x_{11}\leq1$. An endpoint $x_i=1$ deletes
that row and all later rows by a limit. In either block let $z_i$ be the
diagonal of $Z_M$, $-\sqrt{b_i}$ the entry between $i-1$ and $i$,
$\lambda$ the lowest eigenvalue of $Z_M+\operatorname{diag}(v)$,
and $u$ its normalized lowest vector. Put $b_{12}=r_{12}=0$.
Elimination from the last row gives
\[
 y_i=z_i-\lambda-b_{i+1}r_{i+1},\quad
 p_i=x_i+(1-x_i)y_i,\quad
 r_i=\frac{1-x_i}{p_i}=\frac{u(i)}{\sqrt{b_i}\,u(i-1)} .
\]
Here $i=11,\ldots,6$. With $U_5=1$, $U_i=b_i r_i^2 U_{i-1}$
and $U_4=0$ on the left, $U_4=b_5/(z_4-\lambda)^2$ on the right, we get
\[
 \sum_i v_i u(i)^2=\sum_{i=6}^{11}x_i(1-x_i)A_i,\qquad
 A_i=\frac{b_i U_{i-1}}{p_i^2\sum_{j=4}^{11}U_j}.
\]
Factoring out $x_i(1-x_i)$ keeps the coefficients bounded even at a
deleted row.

\medskip
\noindent\textit{Rational certificate.} We give the finite check in \texttt{ho\_ratio.py}.
On each ordered box with lower and upper corners $l,h$, the eigenvalue
is bounded by its values at the corners by the variational principle.
Enclose each corner value by 10 bisections, testing positive definiteness
by elimination. The starting intervals are $[-15/2,-13/2]$ on the left
and $[-13/2,-59/10]$ on the right, by the unperturbed spectrum and the
trial space $F\leq5$. For $y_i$ use the bounds on $\lambda$ and $r_{i+1}$
in the recurrence. Each lower bound on $y_i$ is checked to be positive.
Now $r_i$ decreases in both $x_i$ and $y_i$. Its upper bound can also be
capped at its value for zero potential, by Proposition \ref{weights}
and continuity. Bound $p_i$ at the corners of its two intervals and
substitute in the positive products and sums for $A_i$.

Let $c_i$ be the lower bound for $A_i$ on the left minus the upper bound
on the right. Write $f(x)=x(1-x)$. For $i=11,\ldots,7$, if $c_i<0$
and $l_{i-1}\geq1/2$, add $c_i$ to $c_{i-1}$ and replace $c_i$ by zero.
This only decreases $\sum_i c_i f(x_i)$ since $f$ decreases there.
Accept the box if the coefficients are now all $\geq0$ or if independent
bounds on $f$ give a positive lower bound for the sum. Otherwise bisect
the first coordinate maximizing $2^{6-i}(h_i-l_i)$, imposing the order
on both new boxes. Starting with the unit cube this accepts $2651$
terminal boxes at maximum depth $39$, using rational arithmetic throughout.
This proves the claimed sign.

\medskip
\noindent\textit{Classification.} By Lemma \ref{merger} the outer levels
cross exactly once for $g>r$ with the stated sharp bound. At the crossing
the slope of $E_R-E_L$ is $t\Phi'(t)>0$. For $g\leq r$ we have
$\Phi(t)<1\leq2\eta$, so $E_R<E_L$ for every $t>0$.

To exclude the 2nd central eigenvalue, take $\eta=1/2$
in the compression of Lemma \ref{compression}. The diagonal of the
difference is $24/(F(F+1))$, and the absolute off-diagonal entries are
bounded by
\[
 (375,243,166,115,77,46)/1000
\]
in order, directly by squaring. Multiplying the first row and first
column by $1/2$ gives strict diagonal dominance. Thus the second central
eigenvalue exceeds $E_L$ for $\eta\leq1/2$. At $\eta=1/2$ we have
$E_R<E_L$, and increasing $\eta$ further increases the second central
eigenvalue relative to $E_R$. This proves the theorem.
\end{proof}

The preceding proof depends on the small number of holmium multiplets.
We finish with an analytic comparison in which both spins may be arbitrarily
large. It uses the same component ratios. The idea is to control the low
multiplets by comparison of successive ratios and to sum a geometric bound
for the high multiplets.

\begin{prop}\label{large-d}
If $d=J-I\ge8n$, with $n=2I$, then $\Phi$ has strictly positive
derivative on the positive half-line. The first excitation changes once
from $R$ to $L$ for $g>r$ and stays at $R$ for $g\leq r$.
The sharp bounds of Lemma \ref{merger} hold in this range of spins.
\end{prop}

\begin{proof}
Put $\delta=(L_R-L_L)/t$ and suppose first $\delta\le1$.
At the given $t$ let $D_i=(e_{d+i}-e_{d+1})/t$, so $D_0< D_1=0$.
Let $u,v$ be the positive normalized ground vectors for $R,L$ and denote
by $\lambda_R,\lambda_L$ the two minima with diagonal potential $D_i$
and field coefficient $1$. Thus $\lambda_R-\lambda_L=\delta$. We need
$\sum_i D_i u_i^2<\sum_i D_i v_i^2$ by the derivative formula above.

\medskip
\noindent\textit{Free ratios.} For $n=1$ the left expectation is zero and the right one is negative.
Suppose $n\geq2$. Let $q_i,p_i$ be the magnitudes of the respective off-diagonal entries
joining $i-1$ to $i$. The ratios $x_i=u_i/u_{i-1}$, $y_i=v_i/v_{i-1}$
are bounded above by their values for zero potential, by Proposition \ref{weights}
and continuity. For $f=d+i$ the free values of $q_i/x_i$ and $q_i x_i$
are respectively
\[
 A_i=\frac{(K+f+1)i(f+d-1)}{2f(2f+1)},\qquad
 B_{i-1}=\frac{(K-f+1)(i+1)(f+d)}{2f(2f-1)}.
\]
These follow by substitution into the row equations at energy $-J+1$.
For the left block at $-J$ replace $i(f+d-1)$ by $(i-1)(f+d)$
and $(i+1)(f+d)$ by $i(f+d+1)$. Write $a=n/d\le1/8$.
Thus $A_i\ge8i/9$, $B_{i-1}\le a(i+1)/2$ and $x_i^2,y_i^2\le a$.
For $x_1$ use $A_1\ge d/(d+1)$ and $B_0=n/(d+1)$. For $i\ge2$ the
right bound follows from $9(i+1)\le16i$. The free left ratio squared
is
\[
 \frac{(n-i+1)i}{(i-1)(K+f+1)}
 \frac{2f+1}{2f-1}\frac{f+d+1}{f+d}.
\]
For $i=2$ this simplifies to
$(n-1)(2d+5)/((d+1)(2d+n+3))\le a$.
For $i\ge3$ use $i/(i-1)\le3/2$, $K+f+1>2d$ and the product of the
last 2 fractions less than $4/3$.

\medskip
\noindent\textit{Backward comparison.} Put $P_i=q_i/x_i$, $Q_i=p_i/y_i$ and
$\rho_i=q_i/p_i=1+\theta_i$ for $2\le i\le n$.
Here $\rho_i^2=(i+1)(f+d-1)/((i-1)(f+d+1))$, so $\theta_i$
decreases and $\theta_i\le1/(i-1)$. First $P_i\ge Q_i$.
Indeed the row equations are
\[
 P_i=D_i+(1-d)a_f-\lambda_R-q_{i+1}x_{i+1},\qquad
 Q_i=D_i-(d+1)a_f-\lambda_L-p_{i+1}y_{i+1}.
\]
Subtracting these with $\delta\leq1$ and using backward induction gives
\[
 P_i-Q_i\ge\frac{d(K+1)}{f(f+1)}-
 \frac{q_{i+1}^2-p_{i+1}^2}{P_{i+1}}\ge
 \frac89-2a>0.
\]
We omit terms beyond $n$ throughout. The last bound follows from
$(1-\rho_{i+1}^{-2})B_i\le 2 B_i/i$.

For $W_i=P_i-\rho_i Q_i$ the same row equations give
\[
 W_i=1-\delta+\theta_i(\Gamma_i+\lambda_L+J-D_i)
 +(\theta_i-\theta_{i+1})p_{i+1}y_{i+1}
 +x_{i+1}y_{i+1}W_{i+1},
\]
using $x_j/y_j=1-W_j/P_j$ and omitting terms beyond $n$. Here with $h=f^2-d^2-1$ we have
\[
 \Gamma_i=\frac{d(K+1)}{f(f+1)\theta_i}-J+(d+1)a_f
 =1-\frac{K+1}{2f}\left(1+\frac{h-\sqrt{h^2-4d^2}}{2(f+1)}\right).
\]
Since $h\ge4d$ and $(K+1)/f\le9/8$, this is at least
$1-9(3-\sqrt3)/16>1/4$. Also $\lambda_L+J\ge0$ since $D_i\ge0$ for $i\ge1$.

\medskip
\noindent\textit{Comparison of masses.} Let $m\ge2$ be the first index with $D_m\ge1/4$, taking $m=n+1$ if
there is none. For $2\le i<m$ the negative parts $W_i^-$ sum to at most
$3a/(2(1-a))$. Indeed, if $m\le n$, then $P_m\ge Q_m$ gives
$x_m y_m W_m^-\le\theta_m q_m x_m\le\theta_m B_{m-1}\le3a/2$,
and each preceding step costs a factor at most $a$. Hence for $1\le i<m$,
\[
 r_i=\frac{u_i^2}{v_i^2}
 \le \frac{a}{1-a}\exp\left(2\sum_{j=2}^{m-1}\frac{W_j^-}{A_j}\right)
 \le \frac17\exp(27/112)<1/5,
\]
using $u_1^2\le a$, $v_1^2\ge1-a$ and $1-W_j/P_j\le\exp(W_j^-/A_j)$.
For $m\le i\le\min(n,2m-2)$ the weaker estimate $x_i/y_i\le\rho_i$
now yields
\[
 r_i\le \frac{i(i+1)}{5m(m-1)}<\frac45,\qquad r_m\le3/5.
\]

It remains to control the far tail when $m\le n$. The right minimum is at most $-J+1+B_0$ by the trial vector at $i=0$. Consequently the row equations
give $P_i\ge A_i+D_i-B_0$, and for $i\ge3$,
\[
 D_i x_i^2\le\frac{A_iB_{i-1}}{4(A_i-B_0)}\le\frac{a(i+1)}{7}.
\]
Thus
\[
 \sum_{i\ge2m-1}D_i u_i^2
 \le\frac{a^{m-1}}{7(1-a)}
 \left(2m+\frac{a}{1-a}\right)u_m^2<\frac{u_m^2}{10}
 < D_m(v_m^2-u_m^2).
\]
The coefficient is maximal at $m=2$, $a=1/8$. If $m=n+1$ the first ratio bound already covers every common
index. In both cases the remaining common indices satisfy
$D_i u_i^2\le D_i v_i^2$, and $D_0u_0^2<0$.
This proves the strict expectation inequality under $\delta\le1$.

\medskip
\noindent\textit{Conclusion.} As $t\to\infty$ the scaled difference tends to $1$ from below.
Indeed the two free ground probability vectors have ratio
$\frac{n}{2J}\frac{(f+d)(f-d+1)}{(f-d)(f+d+1)}$ on their common support,
by applying $F_+$ and $F_-$ to $|-J,I\rangle$ as in Lemma 3.2.
This ratio decreases, and the right distribution also has mass at $f=d$.
Thus its expectation of $e_f$ is strictly smaller. Perturbing the simple
free eigenvalues at $1/t=0$ shows that the first correction in $1/t$
is negative. Since the derivative has been proved positive wherever
$\delta\le1$, there can be no earlier point at which $\delta\ge1$.

It remains to exclude the central excitation. At $\eta=1/2$ the diagonal
in Lemma \ref{compression} is at least $d/(2K)\ge4/9$. Each off-diagonal
has magnitude less than $\sqrt{(9/8)^2-1}/3$, by the estimate in that
proof with $\sqrt{(K+1)^2-f^2}$ kept in the numerator and $f\geq d+2$.
Strict diagonal dominance applies. The comparison for $\eta$ on either
side of $1/2$ now follows as in Theorem \ref{horatio}.
\end{proof}

\section{Microwave thresholds in holmium}

We now return to neutral $^{165}{\rm Ho}$. In the electronic level
$4f^{11}6s^2\,{}^4I^\circ_{15/2}$ the values $J=15/2$, $I=7/2$ give
\[
 d=4,\qquad K=11,\qquad n=7=d+3.
\]
We work in GHz, dividing energies by Planck's constant. In particular
$b=\beta B$ for a field $B$ in tesla and $\beta=\mu_B/h$ in GHz/T.
Our reference model retains the magnetic dipole and electric quadrupole
terms of the hyperfine interaction. With $X=\mathbf I\cdot\mathbf J$ it is
\[
 D=AX+Q\frac{3X^2+\frac32 X-I(I+1)J(J+1)}
                   {2I(2I-1)J(2J-1)} .
\]
Here $Q$ is the quadrupole constant. We use the following decimal inputs
for reproducibility.
\[
 \begin{array}{ccl}
 \toprule
 \text{Parameter}&\text{Value}&\text{Units}\\
 \midrule
 A&0.800583173 &{\rm GHz}\\
 Q&-1.66807870 &{\rm GHz}\\
 g&1.1951429&\text{dimensionless}\\
 r&0.0006423&\text{dimensionless}\\
 \beta&13.996244917 &{\rm GHz/T}\\
 \bottomrule
 \end{array}
\]
For $A,Q$ we use the literature column of Table 6.4 in Heinke \cite{Heinke}.
The effective atomic coefficients come from Dankwort and Ferch \cite{DF},
with $r=-g_I$. The two-constant approximation drops higher multipoles,
which were studied explicitly by Dankwort, Ferch and Gebauer \cite{DFG}.
Different fits should be used with their respective Hamiltonians. We neglect
mixing with other electronic levels beyond the effective constants.

To compute $e_F$ replace $X$ by
$x_F=(F(F+1)-I(I+1)-J(J+1))/2$. As a check the successive intervals in GHz are
\[
 \begin{array}{c|rrrrrrr}
 F&4&5&6&7&8&9&10\\ \hline
 e_{F+1}-e_F&4.3093&5.0963&5.8424&6.5408&7.1848&7.7675&8.2822 .
 \end{array}
\]
All are positive, and $r/(g+r)<0.00054$. Theorem \ref{switch} applies.
One can bracket the field before doing any diagonalization of the
hyperfine Hamiltonian. Let $\phi_L$ be the lowest unit vector of $Z_L$
and $\bar e_L=\langle D\phi_L,\phi_L\rangle$. Trial vectors with $F=4$
on the right and with $m_J=-J$ on the left give
\[
 e_4-6.5t\leq L_R\leq e_4-5.1t,\qquad
 e_5-7.5t\leq L_L\leq\bar e_L-7.5t .
\]
Thus $h_4/(2.4-2\eta)\leq t_*\leq(\bar e_L-e_4)/(1-2\eta)$.
For our inputs $\bar e_L-e_4\simeq9.3545$ GHz and the interval in tesla
runs from about $0.107$ to $0.560$. This elementary bracket uses the
actual values of the Zeeman coefficients. In contrast, the bound in
Theorem \ref{horatio} stays sharp when we allow the ratio $r/g$ to vary.

To locate the crossing more precisely we will only need the 3 blocks
of sizes $8,8,7$, corresponding to $M=-4,-3,-5$. The remaining 105 states
are excluded from the competition by Theorem \ref{order}.

\begin{thm}\label{holmium}
For the stated decimal model the ground projection is $-4$, and the lowest
excitation frequency is
\[
 \nu(B)=\min(\nu_+(B),\nu_-(B)),\qquad
 \nu_\pm(B)=E_{-4\pm1}(B)-E_{-4}(B).
\]
The two branches cross just once for $B>0$, with
\[
 0.22545749<B_*<0.22545750,\qquad 5.1006954<\nu_*<5.1006955
\]
in tesla and GHz, respectively. Their slope difference at the crossing is
between $17.57$ and $17.58$ GHz/T.
\end{thm}

\begin{proof}
The analytic part follows from Theorems \ref{order} and \ref{switch}.
We detail the small rational calculation establishing the enclosures.
In the product basis use monomials with squared norms
\[
 w_m=\left[\binom{15}{J+m}\binom7{I+M-m}\right]^{-1},
 \qquad m=m_J.
\]
Then $J_\pm$ acts with coefficient $J\mp m$, and similarly for $I_\pm$.
Hence all matrices and scalar products are rational at rational fields.
For $M=-4,-3,-5$ use the following trial frequencies in GHz.
\[
 q_{-4}=-51.44434866515334636903,\qquad
 q_{-3}=q_{-5}=-46.34365323635406511147.
\]
Take $l=0.2254574960025628713892$ and $u=l+10^{-22}$ in tesla.
At the midpoint set the first coordinate in increasing $m$ order to $1$
and solve the remaining rows of $(H_M-q_M)v=0$. Keep this vector fixed.
Write $R_M(B)$ for its Rayleigh quotient and put $\rho=10^{-18}$.

The following checks use just elimination and weighted dot products. The
short program \texttt{certificate.py} supplies the integer arithmetic.
At each endpoint the compression deleting the first coordinate exceeds
$q_M+2$, by positive elimination pivots. Also
\[
 |R_M-q_M|<10^{-16},\qquad
 \|(H_M-R_M)v\|^2\leq\rho^2\|v\|^2 .
\]
These estimates hold on the entire interval by affinity and convexity.
Interlacing puts the second eigenvalue above $R_M+1$. Thus
$R_M-\rho^2\leq E_M\leq R_M$ by Temple's inequality. Indeed the expectation
of $(H_M-E_M)(H_M-\lambda_2)$ is at least zero, with $\lambda_2$ the
second eigenvalue. The final rational comparisons are
\[
 R_{-3}(l)<R_{-5}(l)-\rho^2,\qquad
 R_{-5}(u)<R_{-3}(u)-\rho^2 .
\]
This certifies the root and frequency bounds.

The normalized trial vector has norm at most $\rho$ off the ground line
of its block. After phase choice its distance from $u_M$ is at most
$2\rho$. Thus an expectation of $G_z=gJ_z-rI_z$ has error at most $40\rho$
since $\|G_z\|<10$. For $m_M=-\langle G_z u_M,u_M\rangle$ this gives
$1.25572<m_{-5}-m_{-3}<1.25574$. Multiplication by $\beta$ proves
the slope estimate.
\end{proof}

The decimal enclosures certify the calculation with fixed inputs.
For comparison with spectroscopy we should distinguish 2 sets of
hyperfine constants. The entries in our table are the dipole and
quadrupole constants after the correction for second-order mixing
within the ground term. The effective constants fitted by Dankwort,
Ferch and Gebauer \cite{DFG} to the 7 observed intervals incorporate
the effect of this mixing. To use the latter directly in a single
electronic level we take
\[
 A'=800.583645\ {\rm MHz},\quad Q'=-1668.00527\ {\rm MHz},\quad
 C'=-1.504\ {\rm kHz},\quad D'=-0.137\ {\rm kHz}.
\]
For clarity, let $W_k$ be the degree $k$ polynomial in $x_F$ orthogonal
to all lower degrees for the weights $2F+1$, normalized by $W_k(x_K)=1$.
These are the normalized scalar multipoles. Indeed the tensor operators
of different ranks are orthogonal for the trace inner product, and
$X^k$ contains only ranks at most $k$. The first $k+1$ powers are linearly
independent up to $k=7$, which identifies their span. In this convention
the effective zero-field energies, up to a common scalar, are
\[
 e_F=A'IJW_1(x_F)+\frac{Q'}4 W_2(x_F)+C'W_3(x_F)+D'W_4(x_F).
\]
The following numerical comparison uses the same $g,r$ in both rows.
The intervals remain strictly positive, so Theorem \ref{horatio} applies
without any new proof of uniqueness.
\[
 \begin{array}{lcc}
 \toprule
 \text{Hyperfine inputs}&B_*\ ({\rm T})&\nu_*\ ({\rm GHz})\\
 \midrule
 A,Q&0.2254574960&5.10069543\\
 A',Q',C',D'&0.2254568253&5.10068025\\
 \bottomrule
 \end{array}
\]
The change is about $-0.67\,\mu{\rm T}$ and $-15.2$ kHz. Independently,
varying $g$ by $+2.5\cdot10^{-6}$ or $r$ by $+4.2\cdot10^{-6}$, the
respective uncertainties quoted by Dankwort and Ferch \cite{DF}, moves
the reference field by $-0.47$ or $+0.72\,\mu{\rm T}$. These are separate
sensitivities. A joint experimental uncertainty would also require the
correlations and the field-dependent corrections to our model. We retain
the 2-term reference for all the holmium calculations below.

For spectroscopy the robust prediction is a crossing near $0.22546$ T
and $5.1007$ GHz. A scan in field would be needed to locate the actual
crossing. Figure 2 gives the 2 transition frequencies over a wider range.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=32cm,y=.58cm,font=\small]
\foreach \y in {0,2,4,6,8}{
 \draw[black!14] (0,\y)--(.4,\y);
 \node[left] at (0,\y) {\y};}
\draw[black!55] (0,8.7)--(0,0)--(.4,0);
\foreach \x in {0,.1,.2,.3,.4}{\draw (\x,0)--++(0,-.12);
 \node[below] at (\x,-.12) {\pgfmathprintnumber{\x}};}
\node[rotate=90] at (-.027,4.4) {Frequency (GHz)};
\node at (.2,-1.15) {Magnetic field (T)};
\draw[black!50,densely dotted] (.2254575,0)--(.2254575,5.1007);
\draw[sea,very thick] plot[smooth] coordinates {(0,0)(.02,.55030)(.04,1.06810)(.06,1.55989)(.08,2.03093)(.10,2.48526)(.12,2.926)(.14,3.35551)(.16,3.77562)(.18,4.18778)(.20,4.59313)(.22,4.99261)(.2254575,5.1007)};
\draw[sea,thick,dashed] plot[smooth] coordinates {(.2254575,5.1007)(.24,5.38696)(.26,5.77682)(.28,6.16271)(.30,6.54507)(.32,6.92427)(.34,7.30063)(.36,7.67444)(.38,8.04593)(.4,8.41530)};
\draw[rust,thick,dashed] plot[smooth] coordinates {(0,4.30930)(.02,4.40884)(.04,4.50366)(.06,4.59194)(.08,4.67332)(.10,4.74811)(.12,4.81683)(.14,4.88005)(.16,4.93834)(.18,4.99223)(.20,5.04218)(.22,5.08859)(.2254575,5.1007)};
\draw[rust,very thick] plot[smooth] coordinates {(.2254575,5.1007)(.24,5.13184)(.26,5.17223)(.28,5.21003)(.30,5.2455)(.32,5.27885)(.34,5.31026)(.36,5.33990)(.38,5.36792)(.4,5.39445)};
\fill (.2254575,5.1007) circle[radius=2pt];
\draw[thin] (.2254575,5.1007)--(.153,6.95)--(.129,6.95);
\node[left] at (.129,6.95) {$225.46$ mT, $5.1007$ GHz};
\node[sea] at (.065,2.8) {$M=-3$};
\node[rust] at (.333,4.65) {$M=-5$};
\end{tikzpicture}
\caption{Transitions from $M=-4$ to the two neighboring sector minima.
The solid curve follows the first excitation. The dashed continuation
tracks the other transition, which can have higher levels below it.}
\end{figure}

A second observable is the relative contribution of each line to the
static transverse response. To specify the normalization, let $G_-=G_+^*$
and $G_x=(G_++G_-)/2$. We recall the familiar relation between transverse
susceptibility and magnetization for a rotation-invariant system. Its
spectral form is particularly useful here.

\begin{prop}\label{sum}
Let $u$ be the ground state at positive $b$, of energy $E$ and moment
$m=-\langle G_z u,u\rangle$. For an orthonormal family of all excited
states $v_j$ with definite projection and frequencies $\nu_j=E_j-E$, one has
\[
 \sum_j\frac{|\langle G_+u,v_j\rangle|^2+
                   |\langle G_-u,v_j\rangle|^2}{\nu_j}
 =\frac{2m}{b}.
\]
Thus the inverse-frequency weights have a normalization involving only the
ground state.
\end{prop}

\begin{proof}
Add $sG_x$ to the Hamiltonian. By joint rotation of the two spins its
lowest eigenvalue is $E(\sqrt{b^2+s^2})$. Its second derivative at zero
is $-m/b$. Second-order perturbation theory gives the same derivative as
$-2\sum_j|\langle G_xu,v_j\rangle|^2/\nu_j$. For each $j$ at most one
of the two circular terms contributes. This proves the formula.
\end{proof}

At the crossing, a decomposition by projection fixes the two lines even
though the energy alone no longer separates them. Their shares can be
enclosed using the same trial vectors as before.

\begin{prop}
For the model in Theorem \ref{holmium}, the two lines at $B_*$ account
together for strictly more than $99.96\%$ of the static transverse response.
Individually their shares are between $0.86901$ and $0.86902$ for $M=-3$
and between $0.13064$ and $0.13065$ for $M=-5$.
\end{prop}

\begin{proof}
Use $b|\langle G_\pm u_{-4},u_{-4\pm1}\rangle|^2/(2m\nu_*)$.
For any operator $T$ of norm at most $N$, replacing the two normalized
vectors by the normalized trials changes the squared matrix element by
at most $8\rho N^2$. The trials give rational squared matrix elements.
With $N=10$ and $8.75546<m<8.75547$, retaining the full rational bounds
in \texttt{certificate.py} gives a sum in $(0.9996567,0.9996568)$ and the
individual bounds above.
\end{proof}

These shares concern a static susceptibility. Absorption peak heights in
a frequency scan depend also on polarization, linewidth and populations.
In particular the weaker line becomes the lower one as the field increases
past the crossing.

How important is the quadrupole term? With $Q=0$ the bounds at the end
of the comparison of the two neighbors in Section 4 give
\[
 \frac{4A}{\beta(g-r)}< B_*^{(0)} < \frac{5A}{\beta(g-r)}.
\]
Numerically the 2 ends are about $0.192$ and $0.239$ T. Diagonalizing
with $Q=0$ gives $B_*^{(0)}\simeq0.21006$ T and a frequency of $4.7522$
GHz. Thus $\gamma t_*\simeq4.387$ in the units of Section 4, compared
with $4$ in the oscillator model. Restoring the quadrupole term shifts the field by
about $15.4$ mT, while leaving its uniqueness intact.

There is also a way to see which of the seven zero-field intervals matter.
Regard $B_*$ as a function of $h_F=e_{F+1}-e_F$, with the Zeeman
coefficients fixed. Put $s=(E_R-E_L)'(B_*)$ and denote by $P_{>F}$ the
sum of the projections onto multiplets of spin larger than $F$.

\begin{prop}\label{intervals}
For the holmium spins and $g>r\geq0$, the crossing field is an analytic
function of the positive intervals, homogeneous of degree one. It satisfies
\[
 \frac{\partial B_*}{\partial h_F}
 =\frac{\|P_{>F}u_L\|^2-\|P_{>F}u_R\|^2}{s}.
\]
At the inputs of Theorem \ref{holmium} all seven derivatives are positive.
\end{prop}

\begin{proof}
The first assertions follow from Theorem \ref{horatio}, simplicity in each block
and a common rescaling of the field and the intervals. With $e_4$ fixed
we have $\partial D/\partial h_F=P_{>F}$. Differentiate the two lowest
eigenvalues at fixed field and then the equation $E_R(B_*)=E_L(B_*)$.
This gives the formula.

For the signs, evaluate the projections on the same rational vectors.
In terms of $X$ and its eight eigenvalues $x_f$ one has
\[
 P_{>F}=\sum_{f>F}\ \prod_{\substack{4\leq j\leq11\\ j\ne f}}
             \frac{X-x_j}{x_f-x_j}.
\]
The trial error in the numerator is at most $8\rho$, since both terms
are expectations of projections. Using also the slope enclosure before
rounding, we get the following values in T/GHz. Each error is less than
one unit of the last place shown.
\[
 \begin{array}{c|c@{\qquad}c|c}
 \toprule
 F&\partial B_*/\partial h_F & F&\partial B_*/\partial h_F\\
 \midrule
 4&4.26657\cdot10^{-2}&8&6.43007\cdot10^{-7}\\
 5&7.43477\cdot10^{-3}&9&7.89102\cdot10^{-9}\\
 6&6.04211\cdot10^{-4}&10&3.80853\cdot10^{-11}\\
 7&2.66352\cdot10^{-5}&&\\
 \bottomrule
 \end{array}
\]
Even the last derivative is separated from zero. The exact bounds are
computed at the end of \texttt{certificate.py}.
\end{proof}

Homogeneity gives a useful check, $\sum_F h_F\,\partial B_*/\partial h_F=B_*$.
The first interval alone contributes about $82\%$ of this sum. In particular
a change of $1$ MHz in that interval, keeping all others fixed, moves the
crossing by about $43\,\mu{\rm T}$ to first order. This calculation also
explains why a precise measurement of the crossing would constrain mainly
the bottom of the multiplet ladder.

The sign pattern deserves some care. Increasing all the intervals in
proportion always increases $B_*$. Increasing just one of them can have
the opposite effect. We give an analytic example, using the same spins.

\begin{prop}
For $r=0$, $h_4=1$ and $h_5=\cdots=h_{10}=N$ with $N$ sufficiently
large, the derivatives of the crossing field with respect to the intervals
$h_4,\ldots,h_{10}$ have signs
\[
 +,\quad +,\quad +,\quad -,\quad -,\quad -,\quad -
\]
in that order.
\end{prop}

\begin{proof}
The formula in Proposition \ref{intervals} applies at any transverse
crossing. Subtract $e_5$ and divide by $t$. As $N\to\infty$ the left
minimum tends to $-13/2$ and the right one to the lowest eigenvalue of
\[
 \begin{pmatrix}
 -51/10-1/t&-\sqrt{476/275}\\
 -\sqrt{476/275}&-39/10
 \end{pmatrix}.
\]
Indeed all rows above $5$ have diagonal tending to infinity with bounded
off-diagonals. Their elimination gives a correction $O(1/N)$ uniformly
on compact positive $t$ intervals. The limiting levels cross at
$t=143/105$ by taking the determinant after adding $13/2$. This crossing
is strict, so the unique crossing for finite $N$ tends to it by bracketing.

The limiting right probability at $5$ is $476/2335$, while the left one
is $1$. For $i=6,\ldots,11$ the last-row recurrence in the proof of
Theorem \ref{horatio} gives
\[
 \frac{u_M(i)}{u_M(i-1)}
 =\frac{t\,c_i\sqrt{i^2-M^2}}{(i-5)N}\big(1+O(1/N)\big)
\]
at the crossing. Thus the ratio of the right to the left squared masses
on $F\geq j$, for $5\leq j\leq11$, tends to
\[
 \frac{476}{2335}\prod_{i=6}^j\frac{i^2-9}{i^2-25}.
\]
This increases from a value below $1$ to a value above $1$. Its values at
$7$ and $8$ are $4284/5137$ and $7140/6071$. This gives the stated signs.
\end{proof}

We finish with another application of Theorem \ref{switch}. In the ground
level of fermionic $^{163}{\rm Dy}$ we have $J=8$, $I=5/2$ and $d=11/2$.
We take the dipole and quadrupole constants $A=162.754272$ MHz and
$Q=1152.8635$ MHz from the compilation of Fuller \cite{Fuller}.
For an illustrative calculation we use $g=1.2415867$ from the even
isotope $^{164}{\rm Dy}$ as a proxy, following the measurements of
Ferch, Dankwort and Gebauer \cite{FDG}. We take $r=0.000147$ from the
nuclear moment of about $0.673$ nuclear magnetons, neglecting shielding.
The successive intervals in GHz are approximately
\[
 0.70196,\quad 0.96126,\quad 1.2854,\quad 1.6831,\quad 2.1629 .
\]
They are positive, $2I=5\leq d+3$ and $\eta<1/200$. Thus the lowest
excitation changes once from $M=-9/2$ to $M=-13/2$. The numerical
values are $B_*\simeq37.61$ mT and $\nu_*\simeq0.7832$ GHz. This
prediction concerns a single atom. The degenerate dysprosium Fermi gas
listed by Chomaz et al. \cite{Chomaz} uses $^{161}{\rm Dy}$, whose
hyperfine constants differ in sign for the dipole term.

\section{Tensor light shifts}

The axial Hamiltonian distinguishes $M=-3$ from $M=-5$ even at their
crossing. Light from a trap can remove this symmetry. Li, Wyart, Dulieu and
Lepers \cite{Li} calculated the scalar, vector and tensor polarizabilities
of holmium. In a different system, Gregory, Blackmore, Aldegunde, Hutson
and Cornish \cite{Gregory} studied polarization-dependent avoided crossings
in ultracold RbCs. Here we compute the coupling of the two specific levels
which determine the first threshold.

Consider a real unit polarization vector making an angle $\theta$ with the
field. By axial symmetry it suffices to take the vector in the $xz$ plane.
The scalar shift drops out of transition frequencies. In a fixed electronic
level the remaining model for linear polarization is
\[
 H(B,\kappa,\theta)=H(B)+\kappa T_\theta,\qquad
 T_\theta=\frac{3(J_z\cos\theta+J_x\sin\theta)^2-J(J+1)}
                    {J(2J-1)} .
\]
Here $\kappa$ is a signed frequency and $J_x=(J_++J_-)/2$. This expression
uses the electronic tensor operator throughout the mixed hyperfine manifold.

We first verify that the permitted coupling actually occurs. For this
argument the sign of the holmium quadrupole constant is useful.

\begin{lem}
In the model of Section 6 the two sector minima satisfy
\[
 |\langle J_+^2 u_{-5},u_{-3}\rangle|>0
\]
for every positive field.
\end{lem}

\begin{proof}
In the product basis write $D=aX-cX^2+\text{scalar}$, where
$a=A+3Q/(2D_0)$, $c=-3Q/D_0$ and $D_0=2I(2I-1)J(2J-1)$.
Here $c>0$ and $a>2cIJ$ by the stated inputs. The diagonal entries $x_i$
of the tridiagonal matrix $X$ have $|x_i|\leq IJ$, and its neighboring
entries are positive. Thus the first off-diagonal of $D$ has entries
\[
 X_{i,i+1}\big(a-c(x_i+x_{i+1})\big)>0,
\]
while its second off-diagonal is negative. The Zeeman term is diagonal.
Conjugation by the signs $(-1)^{I-m_I}$ therefore gives a connected
matrix with all off-diagonals $\leq0$. The ground vectors of both blocks
can be chosen positive in this convention. Since $J_+^2$ preserves $m_I$,
its permitted entries are still positive. At least one such entry exists,
for instance from $m_J=-15/2$, $m_I=5/2$.
\end{proof}

We distinguish the separation at the old field from the minimum obtained
after retuning it. Write $u_R=u_{-3}$, $u_L=u_{-5}$ at $B_*$ and put
\[
 s=\left.\frac{d}{dB}(E_R-E_L)\right|_{B_*},\qquad
 D_2=\langle T_0u_R,u_R\rangle-\langle T_0u_L,u_L\rangle,\qquad
 P_2(x)=\frac{3x^2-1}{2}.
\]
Thus $s>0$ by Section 3, and numerically $D_2\simeq-0.39868$.

\begin{thm}\label{tilt}
Near $B_*$ and for sufficiently small $|\kappa|$ the two excited levels
under consideration have a unique local minimum of their separation at
\[
 B_{\min}=B_*-\frac{\kappa}{s}D_2P_2(\cos\theta)+O(\kappa^2).
\]
The minimum separation in frequency units satisfies
\[
 \Delta_{\min}=|\kappa|\sin^2\theta\,\big(C_*+O(|\kappa|)\big),\qquad
 C_*=\frac{3|\langle J_+^2u_L,u_R\rangle|}{2J(2J-1)}.
\]
The errors are uniform in $\theta$ and $0.18214<C_*<0.18215$ for the
specified model. Axial polarization preserves an exact crossing.
\end{thm}

\begin{proof}
At $B_*$ the doublet is isolated from every other eigenvalue. Project onto
the nearby two-dimensional spectral space by a contour integral of the
resolvent. Project $u_R,u_L$ into this space and multiply the two columns
by the inverse square root of their Gram matrix. This gives a real analytic
orthonormal frame. First derivatives of its matrix of $H$ are the compressed
derivatives of $H$, because the initial restriction is scalar.

Write $x=B-B_*$, let $f$ be the difference of the two diagonal entries of
this matrix and let $w$ be twice its off-diagonal. In a state of definite
$M$ the expectations of $J_x^2,J_y^2$ agree and the mixed term has zero
expectation. Hence
\[
 f=sx+\kappa D_2P_2(\cos\theta)+O((|x|+|\kappa|)^2).
\]
Only the $J_+^2$ term connects $L$ to $R$ at first order. Choose phases
so this matrix element is positive. Then
\[
 w=\kappa\sin^2\theta\,\big(C_*+O(|x|+|\kappa|)\big).
\]
For the factor in the error term, treat the three coefficients of
$J_z^2,J_zJ_x+J_xJ_z,J_x^2$ as independent variables. Rotation by $\pi$
about $z$ reverses the second coefficient and acts by the same sign on the
two original states. Thus $w$ is even in the second coefficient. It
vanishes when the second and third are both zero by conservation of $M$.
Analyticity therefore factors each term by the third coefficient or by the
square of the second, giving the stated uniform expansion with derivatives
in $x$.

The squared separation is $f^2+w^2$. Its second derivative in $x$ at the
unperturbed crossing equals $2s^2$. The implicit function theorem applied
to $ff_x+ww_x=0$ gives the unique local minimum and the displayed shift.
There $f=-ww_x/f_x=O(\kappa^2\sin^4\theta)$, proving the gap formula.
When $\sin\theta=0$ the two blocks remain separate, and $f$ has a simple
zero nearby. Finally the trial-vector calculation of Section 6, now with
$\|J_+^2\|\leq64$, bounds $C_*^2$ between $0.03317581$ and $0.03317582$.
\end{proof}

In particular the angle $\cos^2\theta=1/3$ cancels the leading shift of
the center while keeping two thirds of the maximal first-order separation.
This gives a way to vary one effect while checking the other. The following
table compares the local two-level formula with a direct calculation in
the $128$-dimensional space for $\kappa=100$ kHz. We minimized over the
field separately in each row.
\[
 \begin{array}{ccc}
 \toprule
 \theta& C_*\sin^2\theta &\Delta_{\min}/|\kappa|\ \text{from diagonalization}\\
 \midrule
 0&0&0\\
 \pi/4&0.091071&0.091072\\
 \pi/2&0.182142&0.182142\\
 \bottomrule
 \end{array}
\]

For an illustration with a wavelength, take the calculated real
polarizabilities $\alpha_{\rm scal}=187$, $\alpha_{\rm tens}=-3.5$ in atomic units at
$1064$ nm from Table VI of Li et al. \cite{Li}. For a scalar trap depth
$U_0$ the local magnitude at the trap center is
$|\kappa|=|\alpha_{\rm tens}/\alpha_{\rm scal}|U_0/h$ in Hz. Thus at transverse polarization
the leading separation is about $0.00341\,U_0/h$. A hypothetical depth
$U_0/k_B=100\,\mu{\rm K}$ gives about $7.1$ kHz, corresponding to a
field scale $\Delta_{\min}/s$ of about $4$ mG.

This estimate uses a different wavelength from the $532$ nm trap of
Yip \cite{Yip}. It concerns a single intensity. A cloud samples an intensity
distribution, and an experimental resolution estimate would also need
the field inhomogeneity and the microwave linewidth. In particular the
predicted avoided crossing is much narrower in field than the precision
suggested by quoting $B_*$ to two or three significant figures.

One can also keep the field fixed at $B_*$. The same two-dimensional matrix
then gives a different prediction,
\[
 \Delta_{\rm fixed}=|\kappa|
 \sqrt{D_2^2 P_2(\cos\theta)^2+C_*^2\sin^4\theta}+O(\kappa^2).
\]
In fact the first-order separation at fixed field is positive for every
angle. At $\theta=0$ it is about $0.399|\kappa|$, even though scanning
the field recovers an exact crossing. A frequency scan at a single field
can therefore give a misleading indication of the coupling.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.136cm,y=11.2cm,font=\small]
\foreach \y in {0,0.1,0.2,0.3,0.4}{
 \draw[black!14] (0,\y)--(90,\y);
 \node[left] at (0,\y) {\y};}
\draw[black!55] (0,.42)--(0,0)--(90,0);
\foreach \x in {0,15,30,45,60,75,90}{
 \draw (\x,0)--++(0,-.007);
 \node[below] at (\x,-.007) {\x};}
\node[rotate=90] at (-9,.21) {Separation in units of $|\kappa|$};
\node at (45,-.062) {Polarization angle $\theta$ (degrees)};
\draw[black!45,densely dotted] (54.73561,0)--(54.73561,.36);
\draw[rust,thick,dashed] plot[smooth,domain=0:90,samples=61]
 (\x,{sqrt((.398683*(3*cos(\x)*cos(\x)-1)/2)^2+(.182142*sin(\x)*sin(\x))^2)});
\draw[sea,very thick] plot[smooth,domain=0:90,samples=61]
 (\x,{.182142*sin(\x)*sin(\x)});
\fill (54.73561,.121428) circle[radius=2pt];
\node[rust,anchor=west] at (27,.334) {Fixed field $B_*$};
\node[sea] at (73,.092) {Retuned field};
\node at (65,.366) {$\cos^2\theta=1/3$};
\end{tikzpicture}
\caption{Leading separation of the two excited levels. The curves agree
at the angle for which the leading shift of the crossing field vanishes.
Only the solid curve measures the minimum obtained in a field scan.}
\end{figure}

A direct check would use two polarizations. With axial polarization the
position of the crossing measures the shift $-\kappa D_2/s$ relative to $B_*$.
With transverse polarization the displacement should be half as large
and of opposite sign. The minimum separation should at the same time
increase from zero to $C_*|\kappa|$ to first order. One can eliminate the unknown field origin by subtracting the two
measured positions. In particular the ratio
\[
 \frac{\Delta_{\min}(\pi/2)}
      {s\,|B_{\min}(\pi/2)-B_{\min}(0)|}
 =\frac{2C_*}{3|D_2|}+O(|\kappa|)\simeq 0.305
\]
is independent of the light intensity to leading order, provided that
the intensity is the same in the two measurements.

\section{Magnetic response and dipolar interaction}

A crossing in the excitation spectrum need not leave a singularity in a
ground-state observable. We illustrate this with the dipolar interaction
between two atoms in their lowest internal state. Throughout this section
the light shift is absent and the field is positive.

Write $\mathbf G=g\mathbf J-r\mathbf I$, so the physical magnetic moment
operator is $-\mu_B\mathbf G$. For a single atom the expectation points
along the field. Its component in Bohr magnetons is $m=-dE/db$, with
$E$ the ground energy in the same units as $b$.

\begin{prop}
For $d=J-I>0$ and the general interaction of Section 1, the function $m$
is real analytic with strictly positive derivative on $(0,\infty)$. Its
two limits are
\[
 m_0=d\left((g+r)\frac{J+1}{d+1}-r\right),\qquad
 m_\infty=gJ+rI .
\]
The weak-field correction is
\[
 m=m_0+2b(g+r)^2\frac{(2d+1)c_{d+1}^2}{e_{d+1}-e_d}+O(b^2)
\]
and the approach to $m_\infty$ is of order $b^{-2}$.
\end{prop}

\begin{proof}
Theorem \ref{order} fixes $M=-d$ for the whole interval. Thus
$m=-(g+r)L_{-d}'(t)-rd$. The strict second derivative inequality of
Section 1 applies since this sector has dimension $2I+1$. At $t=0$ its
lowest vector has $F=d$ and $a_d=(J+1)/(d+1)$. Only $F=d+1$ contributes
to the second derivative there. This gives both weak-field formulas.

At large $t$ divide the Hamiltonian in this sector by $t$ and perturb
$Z_{-d}$ by $D_{-d}/t$, ignoring the scalar. Order the product eigenvectors
$\phi_j$ of $Z_{-d}$ by their eigenvalues $z_j=-J+j$, starting at $j=0$.
Simple eigenvalue perturbation gives
\[
 m_\infty-m=\frac{g+r}{t^2}
 \sum_{j=1}^{2I}\frac{|\langle D\phi_0,\phi_j\rangle|^2}{j}+O(t^{-3}).
\]
The sum is positive since $D_{-d}$ and $Z_{-d}$ have no common eigenvector.
\end{proof}

We use the dipolar length convention of Chomaz, Ferrier-Barbut, Ferlaino,
Laburthe-Tolra, Lev and Pfau \cite{Chomaz}. Denote by $m_{\rm at}$ the
atomic mass, to distinguish it from the dimensionless moment. The length is
\[
 a_{\rm dd}(B)=\frac{\mu_0m_{\rm at}\mu_B^2}{12\pi\hbar^2}\,m(B)^2.
\]
For holmium, $m_0=6.8g+2.8r$ and $m_\infty=7.5g+3.5r$. A nominal
$9\mu_B$ gives a good indication of the high-field scale. At low fields
the choice of the hyperfine state makes an appreciable difference.
Here are values in the model of Section 6 with $m_{\rm at}=164.93033$
atomic mass units and $a_0$ the Bohr radius.
\[
 \begin{array}{ccc}
 \toprule
 B\ ({\rm T})&m&a_{\rm dd}/a_0\\
 \midrule
 0^+&8.1288&88.16\\
 0.01&8.2114&89.96\\
 0.05&8.4337&94.90\\
 0.10&8.5852&98.34\\
 0.20&8.7329&101.75\\
 B_*&8.7555&102.27\\
 0.50&8.8723&105.02\\
 1.00&8.9277&106.34\\
 \infty&8.9658&107.25\\
 \bottomrule
 \end{array}
\]
The last row is a limit within a fixed electronic level. The change in the
lowest microwave line at $B_*$ occurs on a smooth part of this curve.

We next quantify the reduction to a scalar magnetic interaction. Li,
Qu\'em\'ener, Wyart, Dulieu and Lepers \cite{HoPair} considered long-range
holmium pairs with a stretched preparation. Here both atoms start at the
bottom of the internal spectrum. Fix their separation $R$ and the unit
vector $\mathbf n$ along the line of centers. Write $\chi$ for its angle
to the field. In the following formulas measure frequencies in Hz and set
\[
 \lambda=\frac{\mu_0\mu_B^2}{4\pi h R^3},\qquad
 W=\lambda T,\qquad
 T=\mathbf G_1\cdot\mathbf G_2-
       3(\mathbf G_1\cdot\mathbf n)(\mathbf G_2\cdot\mathbf n).
\]
This isolates the magnetic contribution. Other forces between the atoms,
including electronic dispersion, are outside this calculation.

For scale, consider the field $B_*$ and a separation of $100$ nm. With
$w=4\lambda(gJ+rI)^2$, the numbers for the magnetic interaction are
\[
 \lambda\simeq12.98\ {\rm Hz},\qquad \lambda m^2\simeq995\ {\rm Hz},
 \qquad w/\nu_*\simeq8.18\cdot10^{-7}.
\]
The following bound then gives an error below $0.0035$ Hz for replacing
the magnetic energy shift in frequency units by its first-order value.
The error is absolute. At an angle where the first-order value
vanishes, the second-order term describes the leading interaction.

\begin{thm}
Let $\nu$ be the one-atom gap, $U=u\otimes u$ the product ground state
and $w=4\lambda(gJ+rI)^2$. Write $\delta$ for the lowest eigenvalue of
$H_1+H_2+W$ minus $2E$. For $2w<\nu$ we have
\[
 V-\frac{\|WU\|^2-V^2}{\nu-2w}\ \leq\ \delta\ <\ V,\qquad
 V=\lambda m^2(1-3\cos^2\chi).
\]
The strict upper bound holds for every $R>0$. At $\cos^2\chi=1/3$ one has
\[
 \delta=-\lambda^2\left(\frac{2m^3}{b}+C_2\right)+O(\lambda^3),
 \qquad C_2>0,
\]
where $C_2$ comes from intermediate states in which both atoms are excited.
In particular the purely magnetic shift at this angle is strictly negative
for every $R>0$ in this model.
\end{thm}

\begin{proof}
Use coordinates with last axis along $\mathbf n$. The three coefficients
of $T$ are $1,1,-2$, and each component of $\mathbf G$ has norm at most
$gJ+rI$ by rotation. Thus $\|W\|\leq w$. The trial expectation on $U$
equals $2E+V$ by the axial symmetry of $u$. The next eigenvalue is at
least $2E+\nu-w$ by the variational principle. The variance on $U$ is
$\|WU\|^2-V^2$. For $2w<\nu$ the lower bound follows from Temple's inequality,
as in Section 6.

For strictness of the upper bound take the field along $z$ and $\mathbf n$
in the $xz$ plane. When $\sin\chi\ne0$, the component of $TU$ with both
atoms in sector $M+1$, where $M=I-J$, equals
\[
 -\frac34\sin^2\chi\,G_+u\otimes G_+u.
\]
It is nonzero by Corollary \ref{lines}. When $\sin\chi=0$, the component
in sectors $M+1,M-1$ is $G_+u\otimes G_-u/2$, also nonzero. Thus $U$
is never an eigenvector at finite separation. The variational upper bound
is strict independently of the size of the interaction.

In the expansion at $\cos^2\chi=1/3$ the coefficient of $G_{1z}G_{2z}$ vanishes, while the coefficient of $G_{1x}G_{2z}$ has square $2$. Thus the
second-order sum over $v_j\otimes u$ and $u\otimes v_j$ is
\[
 4m^2\sum_j\frac{|\langle G_xu,v_j\rangle|^2}{\nu_j}
 =\frac{2m^3}{b}
\]
by Proposition \ref{sum}. The remaining sum is
\[
 C_2=\sum_{j,k}
 \frac{|\langle TU,v_j\otimes v_k\rangle|^2}{\nu_j+\nu_k}.
\]
All denominators are positive, and the component in sectors $M+1,M+1$
just exhibited implies $C_2>0$. The expansion follows by analyticity at
$\lambda=0$. The ground vector remains symmetric under exchange near $\lambda=0$ since
the isolated simple eigenvalue starts in the symmetric subspace.
\end{proof}

At $B_*$, using GHz as the frequency unit in the spectral sums, we find
\[
 2m^3/b\simeq425.39\ {\rm GHz}^{-1},\qquad C_2\simeq15.72\ {\rm GHz}^{-1}.
\]
Thus intermediate states with 2 excited atoms contribute about $3.56\%$.
The 2 lines of Section 6 account for more than $99.96\%$ of the part of this second-order term with one excited atom.
The full coefficient is smooth through $B_*$. Indeed the inverse of
$H_1+H_2-2E$ on the complement of $U$ varies analytically there, even
when two of its positive eigenvalues agree.

The small parameter in this projection is $w/\nu$. At fixed separation
the estimate loses its force as $B$ tends to zero, since the low-field
multiplet becomes degenerate. The limiting length in the table describes
a selected state. A theory of a gas in this regime would also have to
specify the preparation, the collision channels and the short-range
scattering data. The internal spectrum alone does not determine the sound
speed of such a gas.

\phantomsection
\end{document}